\documentclass[12pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}
\newcommand{\cH}{\mathcal H}
\newcommand{\cT}{\mathcal T}
\newcommand{\cB}{\mathcal B}

\title[Singular solutions in dimension four]{Singular Solutions of Fully Nonlinear Uniformly Elliptic Equations in Dimension Four}
\author[B.Z. Chu]{BaoZhi Chu}
\address{Department of Mathematics, Northwestern University,
2033 Sheridan Road, Evanston, IL 60208}
\email{bzchu@northwestern.edu}
\hypersetup{pdftitle={Singular Solutions of Fully Nonlinear Uniformly Elliptic Equations in Dimension Four},pdfauthor={BaoZhi Chu}}
\allowdisplaybreaks[2]
\begin{document}

\begin{abstract}
We construct a $C^{1,1}$ viscosity solution $u$ of a
uniformly elliptic equation $F(D^2u)=0$ in $\R^4$ such that $F$ is
smooth, $u$ is real analytic in $\R^4\setminus\{0\}$, and $u$ is not
twice differentiable at $0$. 
\end{abstract}
\maketitle

\section{Introduction}

In dimension $n\ge 2$, we denote by $\Sym(n)$ the space of $n\times n$ real
symmetric matrices. Let $F:\Sym(n)\to\R$ be a \emph{uniformly
elliptic} operator. Namely, there exist $\Lambda\ge\lambda>0$ such that
\begin{equation}\label{eq-ellipticity}
 \lambda\tr N\le F(M+N)-F(M)\le\Lambda\tr N
 \quad\text{for every }M\in\Sym(n)\text{ and every }N\ge 0.
\end{equation}

Consider the equation
\begin{equation}\label{eq-u}
 F(D^2 u)=0.
\end{equation}

A fundamental question in the study of second-order elliptic
equations is the following. We denote by $B_1$
the open unit ball centered at the origin in $\R^n$. 
\begin{question}\label{q-reg}
Let $u$ be a continuous viscosity solution of \eqref{eq-u} in $B_1$. Must $u$ be in $C^2(B_1)$? 
\end{question}

The answer in dimension two is positive due to a classical result of Nirenberg \cite{Nirenberg} in the 1950s. Over the past two decades, after a series of works progressively bringing down the dimension,
Nadirashvili--Tkachev--Vl\u{a}du\c{t} \cite{NTV} gave a negative answer to this question in dimensions five and higher.

 An important point in Question \ref{q-reg} is that we do not assume convexity or concavity on $F$, since otherwise $u$ must be $C^{2,\alpha}_{\mathrm{loc}}$ by the Evans--Krylov theorem \cite{Evans-82,Krylov-82}.
Some extensions of the Evans--Krylov theorem 
were established by Cabr\'e--Caffarelli \cite{CC-jmpa} and
Caffarelli--Yuan \cite{CY}.
Recently, an extension of Nirenberg's theorem in dimensions three and higher under additional geometric hypotheses was established by the author \cite{Chu}. In \cite{Chu-1}, the author studied the size of singular sets of $u$ in
dimensions five and higher. 
For background and related surveys on Question \ref{q-reg}, see, for example, \cite{Caffarelli1995FullyNE, XX-book, Mooney-review, NTVBook, Teixeira-survey} and references therein.

The solution in \cite{NTV} is given by $P_5(x)/|x|$, where $P_5$ is
the five-dimensional Cartan isoparametric cubic form. It is homogeneous
of degree two, real analytic away from $0$, and not twice differentiable
at $0$. 
Nadirashvili--Vl\u{a}du\c{t} \cite{NV4} shows that the strategy of using homogeneous of degree two functions may not be simply extended to dimension four. 

In this paper, we give a negative answer to Question \ref{q-reg} in
dimension four. In view of \cite{NV4}, we replace
the homogeneous structure by \eqref{eq-rotation} below,
allowing a rotation in two of the four variables.

Write $x=(\xi,\eta)\in\R^2\times\R^2$, and let
$$
 R_\theta:=\begin{pmatrix}
 \cos\theta & -\sin\theta\\ 
 \sin\theta & \cos\theta
 \end{pmatrix}
$$
denote counterclockwise rotation in $\R^2$ through the angle $\theta$.

Our main result is the following.

\begin{theorem}\label{main-thm}
There exist a smooth uniformly elliptic operator $F:\Sym(4)\to\R$ and a viscosity solution $u\in C^{1,1}(\R^4)$ of
\eqref{eq-u} in $\R^4$ 
such that $u$ is real analytic in $\R^4\setminus\{0\}$ and is not
twice differentiable at $0$. Moreover, there exists $\delta_0>0$ such that
\begin{equation}\label{eq-rotation}
 u(r\xi,r\eta)=r^2u(\xi,R_{-\delta_0 \log r}\eta)
 \quad\text{for every }r>0\text{ and }(\xi,\eta)\in\R^4.
\end{equation}
\end{theorem}

In the following, we describe the construction of $u$ in Theorem \ref{main-thm}. Let
$u(0)=0$ and, for $x=(\xi,\eta)\ne0$, let
\begin{equation}\label{def-u}
 u(x):=2\xi\cdot\eta_*+tG(\xi,\eta_*)\quad \text{with}\quad 
 \eta_*:=R_{-2\delta t\log|x|}\eta,
\end{equation}
where $\delta>0$ is sufficiently small constant, and $t>0$ is sufficiently small depending on $\delta$. Here $G$ is homogeneous of degree two defined in \S\ref{sec-2-1}. 
The first term in \eqref{def-u} alone is already not twice differentiable at $0$. It cannot, however, be a solution of
\eqref{eq-u} for any uniformly elliptic $F$. See Remark~\ref{rem-trial}
for details.

Let $\lambda_1(M)$ be the largest eigenvalue of $M\in\Sym(n)$ and
$\norm M:=\sqrt{\tr M^2}$. 
One of the main points in choosing $G$ is to obtain, for some $c>0$,
\begin{equation}\label{eq-chord}
 \lambda_1(A-B)\ge c\norm{A-B}\quad\text{for every }A,B\in\cH,
\end{equation}
where $\cH:=\{D^2u(x)\mid x\in\R^4\setminus\{0\}\}$.
For a compact set $\cH$, estimate \eqref{eq-chord} implies the existence of a
uniformly elliptic operator vanishing on $\cH$, as in \cite{Chu-1}.
Additional steps are needed to further match $u$ to a smooth operator $F$.

 Differentiating
\eqref{def-u} with respect to $t$ at $t=0$ gives
$G(x)+2\delta\det(\xi,\eta)\log|x|^2$, where
$\det(\xi,\eta)=\xi_1\eta_2-\xi_2\eta_1$. The Hessians of this function
at two points on the same ray differ by a multiple of the Hessian of
$\det(\xi,\eta)$. For $z=(a\zeta,b\zeta)$, $a,b\in\R$, $\zeta\in\R^2$,
we have $\det(a\zeta,b\zeta)=0$. This observation
reduces the proof of \eqref{eq-chord} to the estimate in
Proposition~\ref{prop-main}. We will start with
$G_0(x)=2(|\xi|^2-|\eta|^2)\xi\cdot\eta/|x|^2$ and modify the cubic term in its expansion transverse to each of the four planes $\xi=0$, $\eta=0$ and $\xi=\pm\eta$.

As modifications of the construction in Theorem \ref{main-thm}, 
we also obtain the following two different types of singular solutions in dimension four.

\begin{theorem}\label{thm-log}
There exist a smooth uniformly elliptic operator $F:\Sym(4)\to\R$ and
a viscosity solution $u$ of \eqref{eq-u} in $\R^4$ such that $u$ is real analytic in
$\R^4\setminus\{0\}$,  
\[
 u\in\bigcap_{0<\nu<1}C^{1,\nu}(B_1),\quad\text{and}\quad 
 u\notin C^{1,1}(B_r)\quad\text{for any }r>0.
\]
\end{theorem}

In dimension five, Nadirashvili--Vl\u{a}du\c{t} \cite{NV5} realized
$P_5(x)/|x|^{1+\nu}$ as a viscosity solution of some uniformly elliptic equation \eqref{eq-u} in the unit ball for every $0\le \nu<1$. In dimension four, we have the
following result.

\begin{theorem}\label{thm-power}
There exists $\eps_0\in(0,1)$ such that for every $\eps\in(0,\eps_0)$
there exist a smooth uniformly elliptic operator $F:\Sym(4)\to\R$ and
a viscosity solution $u\in C^{1,1-\eps}(B_1)$ of
 \eqref{eq-u} in $B_1\subset\R^4$ such that
$u$ is homogeneous of degree $2-\eps$ and real analytic in $B_1\setminus\{0\}$, but $u\notin C^{1,\nu}(B_r)$ for any
$\nu\in(1-\eps,1]$ and $r\in (0,1]$.
Moreover,
the ellipticity constants of $F$ can be chosen
independently of $\eps$.
\end{theorem}

In Section \ref{sec-construction}, we give a precise definition of $u$ and
derive \eqref{eq-chord} from Proposition~\ref{prop-main}. Sections
\ref{sec-leading} and \ref{sec-rescale} are devoted to the proof of
Proposition~\ref{prop-main}. We complete the proof of
Theorem~\ref{main-thm} in Section~\ref{sec-proof} and outline the
proofs of Theorems \ref{thm-log} and \ref{thm-power} in
Section~\ref{sec-more}.

\section*{AI Disclosure}
The results in this paper are largely obtained and checked by ChatGPT. The author claims no credit for the discovery of the results. The technical details of construction of the singular solutions still need to be went over by human.

\section{Construction of the solution}\label{sec-construction}

\subsection{The definition of \texorpdfstring{$u$}{u}}\label{sec-2-1}
For $x=(\xi,\eta)\in \R^4$, write $\xi=(\xi_1,\xi_2)$ and $\eta=(\eta_1,\eta_2)$,
and let $r:=|x|$. Define
$$
P(x):=2\xi\cdot\eta=2(\xi_1\eta_1+\xi_2\eta_2),\quad \text{and} \quad 
 Q(x):=2\det(\xi,\eta)=2(\xi_1\eta_2-\xi_2\eta_1).
$$
For $x\ne 0$, let
\begin{equation}\label{def-angles}
 \alpha:=\frac{|\xi|^2-|\eta|^2}{r^2},\quad
 \beta:=\frac{P(x)}{r^2},\quad \text{and} \quad 
 \gamma:=\frac{Q(x)}{r^2}.
\end{equation}
Since $P^2+Q^2=4|\xi|^2|\eta|^2$, we have
$\alpha^2+\beta^2+\gamma^2=1$. In particular, $(\alpha,\beta)$ belongs
to the closed unit disk. Let
$$
 \Psi(x):=\alpha^2\beta^2+\gamma^2=(1-\alpha^2)(1-\beta^2), \quad x\in \R^4\setminus\{0\}.
$$
Since $1+\alpha=2|\xi|^2/r^2$, $1-\alpha=2|\eta|^2/r^2$, and
$1\pm\beta=|\xi\pm\eta|^2/r^2$, we have $\Psi=0$ if and only if
$x$ belongs to one of the four planes
\begin{equation}\label{planes}
 \eta=0,\quad \xi=0,\quad \eta=\xi,\quad \text{or}\quad  \eta=-\xi .
\end{equation}

Fix a small number $\delta\in(0,1/2)$. Let
\begin{equation}\label{def-g}
 G(x):=r^2\left(\alpha\beta+
        \frac{\alpha\beta-\gamma}{2}\,\Psi\,\frac{\log(\delta+\Psi)}{\log\delta}\right) \quad \text{for }x\ne 0,
\end{equation}
and $G(0)=0$. Then $G$ is even and homogeneous of degree two.
Let $G_0(x):=r^2\alpha\beta$ for $x\ne0$. Observe that
$\log(\delta+\Psi)/\log\delta$ is equal to $1$ on the four planes in
\eqref{planes} and tends to $0$ as $\delta\to0$ elsewhere. We will see
in Section~\ref{sec-rescale} that $D^2G\to D^2G_0$ uniformly on the
unit sphere and that the third derivatives of $G-G_0$ on the four
planes, away from $0$, are independent of $\delta$.

We now specify the parameters in \eqref{def-u}. With $\delta$ fixed
as in \eqref{def-g}, we take the coefficient of $-\log|x|$ in the
angle of rotation to be $\delta_0:=2\delta t$. Namely, we take
$\eta_*=R_{-\delta_0\log|x|}\eta$. Denote by $O_\theta$ the orthogonal
transformation $O_\theta(\xi,\eta):=(\xi,R_\theta\eta)$. For $t\in\R$,
let
\begin{equation}\label{eq-family}
 u_t(x):=(P+tG)(O_{-\delta t\log |x|^2}x)\quad\text{for }x\ne0,
 \qquad u_t(0):=0.
\end{equation}
We will prove that for every sufficiently small $\delta>0$ there exists
$t_\delta>0$ such that $u=u_t$ satisfies the conclusions of
Theorem~\ref{main-thm} for all $0<t<t_\delta$.

\subsection{The regularity of \texorpdfstring{$u$}{u}}
Fix $t>0$ and let $u=u_t$. By \eqref{def-g} and \eqref{eq-family},
$u$ is real analytic in $\R^4\setminus\{0\}$. For $r>0$, let
$\theta=-\delta_0\log r$. Since $O_\theta O_\phi=O_{\theta+\phi}$
and $P+tG$ is homogeneous of degree two, we have
$u(rx)=r^2u(O_\theta x)$, i.e., \eqref{eq-rotation} holds.
Differentiating with respect to $x\ne0$ gives
\begin{equation}\label{eq-Du}
 Du(rx)=rO_\theta^TDu(O_\theta x),\quad\text{and}\quad
 D^2u(rx)=O_\theta^TD^2u(O_\theta x)O_\theta.
\end{equation}
Taking $|x|=1$ and using the boundedness of $u$, $Du$ and $D^2u$ on
the unit sphere, we obtain
\[
 |u(y)|\le C|y|^2,\qquad |Du(y)|\le C|y|,\qquad
 \norm{D^2u(y)}\le C,\qquad y\in\R^4\setminus\{0\}.
\]
It follows that $u\in C^1(\R^4)$ and $Du(0)=0$. If the line segment
joining $x$ and $y$ does not contain $0$, integration along this segment
gives $|Du(x)-Du(y)|\le C|x-y|$. Otherwise, the same inequality follows
from $|Du(x)|+|Du(y)|\le C(|x|+|y|)=C|x-y|$.

We next show that $u$ is not twice differentiable at $0$.
Let $e_1=(1,0)$, $e_2=(0,1)$ and $p=(e_1,0)$. At $p$ we have
$\alpha=1$, $\beta=\gamma=\Psi=0$. Thus the second term in
\eqref{def-g} and its first derivatives vanish at $p$. Since
$G_0=\alpha P$ and $P(p)=0$, we have $D_\eta G(p)=D_\eta P(p)=2e_1$.
At $p$, the derivative of $\eta_*$ with respect to $\eta$ is the
identity since $|p|=1$ and $\eta=0$. Thus $D_\eta u(p)=2(1+t)e_1$.
Since $O_\theta p=p$, it follows from \eqref{eq-Du} that
\begin{equation}\label{mixed}
 \frac{D_\eta u(re_1,0)-D_\eta u(0)}{r}
     =2(1+t)R_{\delta_0\log r}e_1,\qquad r>0.
\end{equation}
The first component, $2(1+t)\cos(\delta_0\log r)$, has no limit as
$r\downarrow0$. In particular $\partial_{\xi_1}\partial_{\eta_1}u(0)$
does not exist.

\begin{remark}\label{rem-trial}
Neither the first term in \eqref{def-u} alone nor the function
obtained by replacing $G$ by $G_0$ in \eqref{def-u} can be a solution
of \eqref{eq-u} for any uniformly elliptic $F$. Indeed, both are of
the form
$$
 f(x):=2(1+a\alpha)\xi\cdot R_{-\kappa\log|x|^2}\eta
 \quad\text{for }x\ne0,\qquad f(0):=0,
$$
where $a\ge0$ and $\kappa>0$. The proof of \eqref{mixed} applies to
$f$ with $t$ and $\delta_0$ replaced by $a$ and $2\kappa$, respectively.
In particular, $f$ is not twice differentiable at $0$.

Let $w=(-1,1)$. We claim that
$\left.\frac{d}{ds}D^2f(e_1,sw)\right|_{s=0}>0$.
Since $f$ is odd in $\eta$, $D^2_{\eta\eta}f(\xi,0)=0$ for $\xi\ne0$.
Differentiating this identity in $\xi$ shows that the two off-diagonal
blocks vanish. The first diagonal block is the Hessian at $\xi=e_1$ of
\[
 \left.\frac{d}{ds}f(\xi,sw)\right|_{s=0}
 =2(1+a)\big((\xi_2-\xi_1)\cos(\kappa L)+(\xi_1+\xi_2)\sin(\kappa L)\big),
\]
where $L=\log|\xi|^2$. At $\xi=e_1$, $L=0$, $DL=2e_1$ and $D^2L=\operatorname{diag}(-2,2)$.
The gradient of $\cos(\kappa L)$ vanishes there and its Hessian is
$-\kappa^2DL\,DL^T$. The cosine term therefore contributes $4\kappa^2e_1e_1^T$
inside the parentheses. With $v=(1,1)^T$, the Hessian of the sine term is
$\kappa(D^2L+v\,DL^T+DL\,v^T)=2\kappa vv^T$. The first block is therefore
$4\kappa(1+a)\left(\begin{smallmatrix}1+2\kappa&1\\1&1\end{smallmatrix}\right)>0$.

For the second block we need the third derivatives of $f(e_1,\eta)$
at $\eta=0$. Since $\alpha=1-2|\eta|^2+O(|\eta|^4)$ and
$\log(1+|\eta|^2)=|\eta|^2+O(|\eta|^4)$, we have
\[
 f(e_1,\eta)=2(1+a)\eta_1+
 (-4a\eta_1+2\kappa(1+a)\eta_2)|\eta|^2+O(|\eta|^5).
\]
The Hessian of a homogeneous cubic is linear, so its derivative along
$w$ equals its value at $w$. For $(d\cdot\eta)|\eta|^2$ this value is
$2((d\cdot w)I+dw^T+wd^T)$. Thus the second block is
\[
 8a\begin{pmatrix}3&-1\\-1&1\end{pmatrix}
 +4\kappa(1+a)\begin{pmatrix}1&-1\\-1&3\end{pmatrix}>0.
\]
All three $2\times 2$ matrices above have positive determinant and
positive first diagonal entry. This proves the claim. Consequently,
$D^2f(e_1,sw)>D^2f(e_1,0)$ for all sufficiently small $s>0$. If $f$
were a viscosity solution, then at both points it would satisfy
\eqref{eq-u} in the classical sense since it is smooth there. This
contradicts \eqref{eq-ellipticity}. The same contradiction holds in
$B_1$, since \eqref{eq-Du} for $f$ with $r=1/2$ and
$\theta=-2\kappa\log r$ gives
$D^2f(rO_\theta^Tx)=O_\theta^TD^2f(x)O_\theta$ at both points.
\end{remark}

\subsection{An estimate on the unit sphere}
Since $D^2u_0=D^2P$ is constant, to compare the Hessians of $u_t$
at two points for $t$ small, we first consider
\[
 H(x):=\left.\frac{\partial}{\partial t}D^2u_t(x)\right|_{t=0},
 \qquad x\ne0 .
\]
Since $P(O_\theta x)=P(x)\cos\theta-Q(x)\sin\theta$ and the function
in \eqref{eq-family} is smooth in $(t,x)$ away from $x=0$, we have
\begin{equation}\label{eq-H}
 H(x)=D^2G(x)+\delta D^2\big(Q(x)\log|x|^2\big).
\end{equation}
Indeed, at $t=0$ the derivatives of the two terms in \eqref{eq-family}
are $\delta Q(x)\log|x|^2$ and $G(x)$, respectively.

Let $I$ denote the identity matrix and $J_0:=R_{\pi/2}$. The symmetric
matrices of $P$ and $Q$ are, respectively,
$$
 K=\begin{pmatrix}0&I\\ I&0\end{pmatrix} \quad \text{and}\quad
 J=\begin{pmatrix}0&-J_0\\ J_0&0\end{pmatrix}.
$$
In fact $x^TKx=P(x)$ and $x^TJx=-2\xi\cdot J_0\eta=Q(x)$, so
$D^2P=2K$ and $D^2Q=2J$. Since $J^2=I_4$ and $\tr J=0$, its eigenvalues
are $1,1,-1,-1$. The same holds for $K$.

Since $G(rx)=r^2G(x)$ and
$Q(rx)\log|rx|^2=r^2Q(x)(\log|x|^2+2\log r)$ for $r>0$,
differentiating twice with respect to $x$ gives
\begin{equation}\label{scale-H}
 H(rx)=H(x)+4\delta J\log r .
\end{equation}
Thus $z^TH(rx)z$ is independent of $r$ whenever $z^TJz=Q(z)=0$.
Let
\[
 \cT:=\{z\in\R^4\mid Q(z)=0\}
    =\{(a\zeta,b\zeta)\mid a,b\in\R,\ \zeta\in\R^2\}.
\]
Indeed, two planar vectors have zero determinant precisely when they
are linearly dependent.

Let $\Sph^3:=\{x\in\R^4\mid |x|=1\}$. Since $H(p)=H(-p)$, for
$p,q\in\Sph^3$ we let $d(p,q):=\min\{|p-q|,|p+q|\}$.
The following proposition is the main ingredient in the proof of
Theorem~\ref{main-thm}.

\begin{proposition}\label{prop-main}
For every sufficiently small $\delta>0$ there exists $c_\delta>0$ such
that for any $p,q\in\Sph^3$ there is a unit vector $z\in\cT$ satisfying
\begin{equation}\label{eq-main}
 z^T\big(H(p)-H(q)\big)z\ge c_\delta d(p,q).
\end{equation}
\end{proposition}

We prove Proposition~\ref{prop-main} in Sections~\ref{sec-leading}
and~\ref{sec-rescale}. We first show how it yields \eqref{eq-chord}.

\subsection{Comparison of the Hessians at two points}\label{sec-compare}

Fix $\delta$ as in Proposition~\ref{prop-main}. In this subsection,
$c,C$ denote positive constants which may depend on $\delta$, but
are independent of $0<t\le1$. For a matrix $M$, we write
$\norm M=(\sum_{i,j}M_{ij}^2)^{1/2}$, which agrees with our earlier
notation for symmetric matrices. By the Cauchy--Schwarz inequality,
$|Mh|\le\norm M|h|$ and $\norm{MN}\le\norm M\norm N$. For symmetric
matrices $M,N$ we also have
$|\lambda_1(M)-\lambda_1(N)|\le\norm{M-N}$. Indeed, taking a unit
eigenvector $h$ of $M$ corresponding to $\lambda_1(M)$, we have
$\lambda_1(M)=h^TNh+h^T(M-N)h\le\lambda_1(N)+\norm{M-N}$.
Interchanging $M,N$ gives the other inequality.

We first show that
\begin{equation}\label{eq-all}
 \lambda_1\big(H(p)-H(q)+\tau J\big)\ge c\big(d(p,q)+|\tau|\big)
 \quad\text{for all }p,q\in\Sph^3,\ \tau\in\R.
\end{equation}
Replacing $q$ by $-q$ if necessary, we may assume $p\cdot q\ge0$.
Then $|p-q|=d(p,q)$ and $|(1-s)p+sq|^2\ge (1-s)^2+s^2\ge1/2$ for
$0\le s\le1$. Since $H$ is smooth away from $0$, integration along
this segment gives $\norm{H(p)-H(q)}\le C d(p,q)$.
Taking the unit vector $z$ in \eqref{eq-main} and using $z^TJz=0$
gives the lower bound $c_\delta d(p,q)$ in \eqref{eq-all}.
On the other hand, since $\lambda_1(\tau J)=|\tau|$, we have the
lower bound $|\tau|-C d(p,q)$. The first bound suffices when
$|\tau|\le 2C d(p,q)$ and the second when $|\tau|>2C d(p,q)$.

For $\theta\in\R$ and $p\in\Sph^3$, let
$A(\theta,p):=O_\theta^TD^2u_t(p)O_\theta$. By \eqref{eq-Du},
\begin{equation}\label{def-A}
 \cH=\{A(\theta,p)\mid 0\le\theta\le2\pi,\ p\in\Sph^3\}.
\end{equation}
Indeed, given $x\ne0$, take $r=|x|$, $\theta=-\delta_0\log r$, and
$p=O_\theta x/r$. Conversely, given $\theta,p$, take
$r=\exp(-\theta/\delta_0)$ and $x=rO_\theta^Tp$.

We claim that for $t>0$ sufficiently small, if $|\theta-\phi|\le\pi$
and $L:=A(\theta,p)-A(\phi,q)$, then
\begin{equation}\label{eq-both}
 c'\big(|\theta-\phi|+t d(p,q)\big)\le\lambda_1(L)
 \le\norm L\le C'\big(|\theta-\phi|+t d(p,q)\big)
\end{equation}
for some $c',C'>0$ independent of $t$. By periodicity we may always
choose $|\theta-\phi|\le\pi$. Thus \eqref{eq-both} implies \eqref{eq-chord}.

To prove the claim, let $H_t:=(D^2u_t-2K)/t$. On $1/2\le|x|\le2$,
$$
 H_t(x)=\int_0^1\left.\frac{\partial}{\partial a}D^2u_a(x)\right|_{a=st}\,ds,
 \qquad \norm{H_t-H}_{C^1}\le Ct.
$$
The estimate follows from the mean value theorem since the integrand
and its first derivatives in $x$ are smooth in $a$ on $[0,1]$.
By evenness and the segment argument above,
$$
 \norm{H_t(p)-H_t(q)-H(p)+H(q)}\le Ct d(p,q).
$$
Consequently, for $t$ small, \eqref{eq-all} holds with $H_t$ in place
of $H$ and $c$ replaced by $c/2$.

Let $\vartheta=(\theta+\phi)/2$ and $a=(\theta-\phi)/2$. Since
$P(O_ax)=P(x)\cos a-Q(x)\sin a$, we have
$O_a^TKO_a=K\cos a-J\sin a$. It follows that
\begin{align*}
 O_\vartheta L O_\vartheta^T
 &=O_a^TD^2u_t(p)O_a-O_{-a}^TD^2u_t(q)O_{-a}\\
 &=-4(\sin a)J+t\big(H_t(p)-H_t(q)\big)+E,\qquad
 \norm E\le Ct|a|.
\end{align*}
Indeed, $\norm{O_a-I}^2=4(1-\cos a)\le2a^2$, and for any matrix $M$,
$\norm{O_a^TMO_a-M}\le2\norm M\norm{O_a-I}$. Apply this to $H_t(p)$
and $H_t(q)$, which are uniformly bounded.

Orthogonal conjugation preserves the norm and the eigenvalues.
Using \eqref{eq-all} for $H_t$ with $\tau=-4\sin a/t$, we obtain
$$
 \lambda_1(L)\ge \frac c2\big(t d(p,q)+4|\sin a|\big)-Ct|a|.
$$
Since $2|a|/\pi\le|\sin a|\le|a|$ for $|a|\le\pi/2$, this gives
the first inequality in \eqref{eq-both} for $t$ sufficiently small.
The last one follows from $\norm J=2$ and
$\norm{H_t(p)-H_t(q)}\le C d(p,q)$. This proves the claim.

We note that \eqref{eq-chord} also holds on $\cH\cup\{0\}$, possibly
with a smaller $c$. Indeed, $D^2u_t(p)=2K+tH_t(p)$, so
$\lambda_1(\pm A(\theta,p))\ge2-Ct$ and $\norm{A(\theta,p)}\le4+Ct$.
In particular, $0$ is an isolated point of $\cH\cup\{0\}$ for $t$ small.

\section{The Hessian of \texorpdfstring{$G_0$}{G0}}\label{sec-leading}

Recall that $G_0(x)=|x|^2\alpha\beta$. As we will see in
Lemma~\ref{lem-limit}, $H$ converges to $D^2G_0$ uniformly on
$\Sph^3$ as $\delta\to0$. We first determine when
$z^T(D^2G_0(p)-D^2G_0(q))z$ can be nonnegative for every $z\in\cT$.
When $q$ tends to $p$, we need the corresponding assertion for a
directional derivative.

In this section and the next, for a scalar-, vector-, or matrix-valued
function $W$, we write
$$
 \Delta W:=W(p)-W(q)\quad\text{or}\quad
 \Delta W:=D_hW(p)=\left.\frac{d}{ds}W(p+sh)\right|_{s=0},
$$
with the same choice for all the functions in each case.

\begin{proposition}\label{prop-planes}
Suppose that
\begin{equation}\label{eq-onesign}
 z^T\Delta(D^2G_0)z\ge0\quad\text{for every }z\in\cT.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\Delta W=W(p)-W(q)$, $p,q\in\Sph^3$, $p\ne\pm q$, then
$p$ and $q$ belong to the same plane in \eqref{planes}.
\item If $\Delta W=D_hW(p)$, $p\in\Sph^3$, $h\ne0$ and $h\cdot p=0$,
then $p$ belongs to one of the planes in \eqref{planes}.
\end{enumerate}
\end{proposition}

\subsection{The restriction of a quadratic form to \texorpdfstring{$\cT$}{T}}

Let $f$ be a $C^2$ function in a neighborhood of $x\in\R^4$.
For $z=(a\zeta,b\zeta)$, each coefficient of $a^2,2ab,b^2$ in
$\frac12z^TD^2f(x)z$ is a quadratic form in $\zeta\in\R^2$.
Since every $M\in\Sym(2)$ is the sum of $\frac12(\tr M)I$ and a
matrix of trace zero, we can write uniquely
\begin{equation}\label{eq-decompose}
 \begin{split}
 \tfrac12 z^TD^2f(x)z={}&
 (a^2 A_{11}+2ab A_{12}+b^2 A_{22})|\zeta|^2\\
 &+\zeta^T(a^2 B_{11}+2ab B_{12}+b^2 B_{22})\zeta.
 \end{split}
\end{equation}
Here $A=(A_{ij})\in\Sym(2)$ and $B_{ij}\in\Sym(2)$ with $\tr B_{ij}=0$.

Suppose $z^T\Delta(D^2f)z\ge0$ for every $z\in\cT$, where we assume
$f$ is $C^3$ if $\Delta$ denotes a derivative. Applying $\Delta$ to
\eqref{eq-decompose}, taking $\zeta=e_1,e_2$ and adding, we obtain
$$
 a^2\Delta A_{11}+2ab\Delta A_{12}+b^2\Delta A_{22}\ge0
 \quad\text{for all }a,b\in\R,
$$
i.e., $\Delta A\ge0$. We will use the following two implications,
\begin{align}
 \Delta A_{11}=0&\quad\Longrightarrow\quad
 \Delta B_{11}=\Delta B_{12}=0,\label{eq-row}\\
 \Delta A=0&\quad\Longrightarrow\quad
 \Delta B_{11}=\Delta B_{12}=\Delta B_{22}=0.\label{eq-allzero}
\end{align}
Indeed, if $\Delta A_{11}=0$, taking $a=1$, $b=0$ gives
$\zeta^T\Delta B_{11}\zeta\ge0$ for every $\zeta$. Since
$\tr\Delta B_{11}=0$, both eigenvalues vanish. Thus $\Delta B_{11}=0$.
For $a=1$ and fixed $\zeta$, the right hand side of \eqref{eq-decompose}
after applying $\Delta$ is now a nonnegative polynomial in $b$ vanishing
at $b=0$. Its derivative at $0$ vanishes, i.e.,
$$
 \Delta A_{12}|\zeta|^2+\zeta^T\Delta B_{12}\zeta=0
 \quad\text{for every }\zeta\in\R^2.
$$
By uniqueness of the decomposition, $\Delta A_{12}=0$ and
$\Delta B_{12}=0$. If also $\Delta A_{22}=0$, taking $a=0$, $b=1$
gives $\Delta B_{22}=0$ in the same way.

\subsection{Coordinates and the Hessian}

Suppose $\xi\ne0$. Since $\xi$ and $J_0\xi$ are orthogonal and of
the same length, we may write $\eta=s_1\xi+s_2J_0\xi$, where
$J_0=R_{\pi/2}$. Let
$$
 s=(s_1,s_2)=\frac{1}{|\xi|^2}\big(\xi\cdot\eta,\det(\xi,\eta)\big) \quad \text{and}
 \quad e:=\frac{\xi}{|\xi|}.
$$
For $v=(v_1,v_2)\in\R^2$ put
$$
 [v]:=\begin{pmatrix}v_1&-v_2\\v_2&v_1\end{pmatrix}=v_1I+v_2J_0,
 \qquad S:=[s],\quad\text{and}\quad R:=[e].
$$
Then $\eta=S\xi$ and $R$ is the rotation taking $e_1$ to $e$. Since
$|\eta|^2=|s|^2|\xi|^2$, the point with coordinates $(s,e)$ on $\Sph^3$ is
$(e,Se)/\sqrt{1+|s|^2}$. On the set $|\xi|=1$ it is $(e,Se)$. In both cases replacing
the point by its negative leaves $s$ unchanged and replaces $e$ by $-e$.

Since $J_0^T=-J_0$ and $J_0^2=-I$,
the matrices $[v]$ and their transposes commute with each other and $[v]^T[v]=|v|^2I$.
Also $[v]u=[u]v$ since both sides equal $(u_1v_1-u_2v_2,u_1v_2+u_2v_1)$.
If $e=(\cos\theta,\sin\theta)$, then $R^2=R_{2\theta}$. Thus $R^2$ determines $e$ up to
sign. Also $D_h(R^2)=2R[D_he]$, since $R$ commutes with $[D_he]$.
In particular $D_h(R^2)=0$ implies $D_he=0$.

Let $E=\operatorname{diag}(1,-1)$ and write $u\otimes v=uv^T$. Then
\begin{equation}\label{eq-product}
 u\otimes v+v\otimes u-(u\cdot v)I=[u][v]E.
\end{equation}
Indeed, both sides are symmetric with trace zero and first column $[u]v$. Every symmetric
matrix $L$ of trace zero in dimension two has the form $[w]E$, where $w$ is its first
column. Since $E[v]=[v]^TE$, we have $L[v]=[v]^TL$. Moreover $[v]L$ and $L[v]$ are
again symmetric with trace zero, since each is a product of a matrix of the form $[u]$
with $E$ on the right.

\begin{lemma}\label{lem-calc}
Suppose $f(\xi,\eta)=|\xi|^2g(s)$, with $g$ of class $C^2$. Write
$\frac12D^2g=\kappa I+L$, where $\kappa=\frac14\tr D^2g$ and $\tr L=0$. Then the coefficients
in \eqref{eq-decompose} satisfy
\begin{align}
 A_{11}&=g-Dg\cdot s+\kappa|s|^2,\qquad
 A_{12}=\tfrac12 g_{s_1}-\kappa s_1,\qquad A_{22}=\kappa,\label{eq-A}\\
 B_{22}&=R^2L,\qquad B_{12}=-B_{22}S,\qquad B_{11}=B_{22}S^2.\label{eq-B}
\end{align}
\end{lemma}

\begin{proof}
Let $z=(a\zeta,b\zeta)$. In the following, a prime denotes
differentiation in the direction $z$. Differentiating $[\xi]s=\eta$
and using $[\zeta]s=S\zeta$, we have
$$
 [\xi]s'=(bI-aS)\zeta,\qquad
 s'=\frac{1}{|\xi|}R^TT\zeta,\quad\text{where }T:=bI-aS.
$$
On the other hand, $|\xi|^2s=(\xi\cdot\eta,\det(\xi,\eta))$, so
$(|\xi|^2s)''=2ab|\zeta|^2e_1$. Since $(|\xi|^2)''=2a^2|\zeta|^2$,
the product rule gives
$$
 2(|\xi|^2)'s'+|\xi|^2s''=2a|\zeta|^2(be_1-as).
$$
Using these two identities in the differentiation of $f=|\xi|^2g(s)$
gives
\begin{align*}
 \tfrac12 z^TD^2f(x)z
 &=a^2|\zeta|^2g+\tfrac12 Dg\cdot\big(2(|\xi|^2)'s'+|\xi|^2s''\big)
   +\tfrac12|\xi|^2(s')^TD^2g\,s'\\
 &=|\zeta|^2\big(a^2g+aDg\cdot(be_1-as)+\kappa|be_1-as|^2\big)
   +\zeta^TRT^TLTR^T\zeta.
\end{align*}
Here we used $T=[be_1-as]$, so $|T\zeta|^2=|be_1-as|^2|\zeta|^2$.
Since $T^TL=LT$, $LR^T=RL$, and $T$ commutes with $R^T$, we have
$$
 RT^TLTR^T=RLT^2R^T=R^2L(b^2I-2abS+a^2S^2).
$$
Each coefficient of the last matrix is symmetric and has trace zero.
Expanding $|be_1-as|^2=b^2-2abs_1+a^2|s|^2$ and comparing the
coefficients of $a^2,2ab,b^2$ with \eqref{eq-decompose} gives
\eqref{eq-A} and \eqref{eq-B}.
\end{proof}

\subsection{An inequality on the unit disk}

We apply Lemma~\ref{lem-calc} to $G_0$. Put $\tau=|s|^2$ and $\psi(\tau)=(1-\tau)/(1+\tau)$.
Here $\alpha=\psi(\tau)$ and $\beta=2s_1/(1+\tau)$. Since $|x|^2=|\xi|^2(1+\tau)$, we have
$G_0=|\xi|^2g(s)$ with $g(s)=2s_1\psi(\tau)$. We claim that
\begin{equation}\label{eq-A0}
 A=\begin{pmatrix}
 \beta(1-\alpha)^2 & \alpha(1+\beta^2)\\ \alpha(1+\beta^2)& -\beta(1+\alpha)^2
 \end{pmatrix},
 \qquad L=-\frac{4S(I-S^2)}{(1+\tau)^3}E .
\end{equation}
Indeed $D\tau=2s$ and $Dg=2\psi e_1+4s_1\psi's$. Differentiating once more gives
\[
 \tfrac12D^2g=2\psi'(e_1\otimes s+s\otimes e_1+s_1I)+4s_1\psi''s\otimes s.
\]
Since $\tr(e_1\otimes s)=s_1$ and $\tr(s\otimes s)=\tau$, taking
half the trace and using $\psi'=-2/(1+\tau)^2$, $\psi''=4/(1+\tau)^3$, we get
$\kappa=4s_1\psi'+2s_1\tau\psi''=-8s_1/(1+\tau)^3$. Since $Dg\cdot s=g+4s_1\tau\psi'$, formula
\eqref{eq-A} gives
\[
 A_{11}=-4s_1\tau\psi'+\tau\kappa=\frac{8s_1 \tau^2}{(1+\tau)^3},\qquad
 A_{12}=\psi+2s_1^2\psi'-s_1\kappa=\psi+\frac{4s_1^2(1-\tau)}{(1+\tau)^3}.
\]
Together with $A_{22}=\kappa$, these give the stated matrix since $1-\alpha=2\tau/(1+\tau)$ and
$1+\alpha=2/(1+\tau)$. Subtracting $\kappa I$ from $\frac12D^2g$ and using \eqref{eq-product} for
$(u,v)=(e_1,s),(s,s)$ yields
\[
 L=(2\psi'S+2s_1\psi''S^2)E
   =-\frac{4S}{(1+\tau)^3}\big((1+\tau)I-2s_1S\big)E.
\]
Multiplying $S+S^T=2s_1I$ by $S$ gives $2s_1S=S^2+\tau I$.
This proves \eqref{eq-A0}.

The formula for $A$ holds also at $\xi=0$, $x\ne0$, by continuity of $D^2G_0$ and of
$\alpha,\beta$. For $\xi\ne0$ we have $L=0$ precisely when $s=0$ or $s=\pm e_1$. In fact $S$ is
invertible for $s\ne0$, and $S^2=I$ is equivalent to $s_1^2-s_2^2=1$, $2s_1s_2=0$.
The three possibilities for $s$ correspond to $\eta=0$ or $\eta=\pm\xi$. Thus away from
the four planes \eqref{planes}, $B_{22}=R^2L$ is invertible. Here we used that a nonzero
symmetric matrix of trace zero in dimension two has nonzero determinant, since it equals
$[w]E$ with determinant $-|w|^2$ for some $w\ne0$.

To decide when $\Delta A\ge0$, put $\Phi(\alpha,\beta)=(\alpha(1+\beta^2),\beta(1+\alpha^2))$. Adding and
subtracting the diagonal entries of $A$ in \eqref{eq-A0} gives
\[
 A=-2\alpha\beta I+\begin{pmatrix}\Phi_2&\Phi_1\\ \Phi_1&-\Phi_2\end{pmatrix}.
\]
The characteristic polynomial of $\Delta A$ is
$(\lambda+\Delta(2\alpha\beta))^2-|\Delta\Phi|^2$. Thus $\Delta A$ has eigenvalues
$-\Delta(2\alpha\beta)\pm|\Delta\Phi|$.

\begin{lemma}\label{lem-disk}
For any two distinct points of the closed unit disk,
$|\Delta\Phi|>|\Delta(2\alpha\beta)|$. The same inequality holds for
the derivative in any nonzero direction at any point of the disk
other than $(\pm1,0),(0,\pm1)$.
\end{lemma}

\begin{proof}
Write the two points as $(a,b)+v$ and $(a,b)-v$, where
$v=(v_1,v_2)\ne0$, and let $w=(b,a)$. By the definition of $\Phi$,
$$
 \tfrac12\Delta\Phi=Nv,\quad
 \tfrac12\Delta(2\alpha\beta)=2w^Tv,\quad\text{where}\quad
 N=\begin{pmatrix}1+b^2+v_2^2&2ab\\2ab&1+a^2+v_1^2\end{pmatrix}.
$$
For the derivative at $(a,b)$ in the direction $v$, we have
$D_v\Phi=Nv$ and $D_v(2\alpha\beta)=2w^Tv$, with $v_2^2,v_1^2$
omitted from the two diagonal entries of $N$. In either case it
suffices to prove $2|w^Tv|<|Nv|$.

Write $N=\operatorname{diag}(d_1,d_2)+2ww^T$. In the first case,
adding $|(a,b)\pm v|^2\le1$ gives $a^2+b^2+|v|^2\le1$, so $|a|,|b|<1$.
In the second case this follows from the exclusion of the four points.
Thus in both cases $d_i\ge1-w_i^2>0$ for $i=1,2$. In particular,
$N>0$.

Let $u_i=w_i/d_i$, $i=1,2$, and $u=(u_1,u_2)$. Then
$Nu=(1+2w^Tu)w$. Since $w_i u_i\ge0$ and
$$
 u_i^2\le(d_i+w_i^2)u_i^2=w_i u_i+(w_i u_i)^2,
$$
we have $|u|^2\le w^Tu+(w^Tu)^2$. Hence $2|u|<1+2w^Tu$. Since
$Nv\ne0$, it follows that
$$
 2|w^Tv|=\frac{2|u^TNv|}{1+2w^Tu}
 \le\frac{2|u|}{1+2w^Tu}|Nv|<|Nv|.
$$
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop-planes}]
By \eqref{def-angles}, the four planes in \eqref{planes} correspond respectively to
$(\alpha,\beta)=(1,0),(-1,0),(0,1),(0,-1)$. Indeed $\alpha=\pm1$ forces $\eta=0$ or $\xi=0$,
respectively, and $1\mp \beta=|\xi\mp\eta|^2/|x|^2$.

By \eqref{eq-onesign}, $\Delta A\ge0$.

\smallskip
\noindent\emph{Proof of (i).}
If $(\alpha(p),\beta(p))\ne(\alpha(q),\beta(q))$, Lemma~\ref{lem-disk}
gives $-\Delta(2\alpha\beta)-|\Delta\Phi|<0$, contradicting $\Delta A\ge0$.
Thus $(\alpha(p),\beta(p))=(\alpha(q),\beta(q))$. If this is one of the
four points listed above, (i) follows.

Otherwise $B_{22}$ and $L$ in \eqref{eq-B} are invertible at both
$p$ and $q$. By \eqref{eq-A0}, $\Delta A=0$. Hence
$\Delta B_{12}=\Delta B_{22}=0$ by \eqref{eq-allzero}. Since
\[
 S=-B_{22}^{-1}B_{12},\qquad s=Se_1,\qquad R^2=B_{22}L^{-1}
\]
and $L$ is a function of $s$ by \eqref{eq-A0}, $s$ and $R^2$ have
the same values at $p$ and $q$. As $R^2$ determines $e$ up to sign
and the corresponding point of $\Sph^3$ is $(e,Se)/\sqrt{1+|s|^2}$,
we have $p=\pm q$, a contradiction.

\smallskip
\noindent\emph{Proof of (ii).}
Suppose $p$ does not belong to any of the four planes. By the
derivative inequality in Lemma~\ref{lem-disk} and $\Delta A\ge0$,
we have $D_h\alpha(p)=D_h\beta(p)=0$. Thus
$D_h A(p)=0$ and $D_hB_{12}(p)=D_hB_{22}(p)=0$. Differentiating
the three identities in the proof of (i) in the order written gives
$D_hS(p)=0$, $D_hs(p)=0$ and $D_h(R^2)(p)=0$. Hence $D_he(p)=0$.
Differentiating $x/|x|=(e,Se)/\sqrt{1+|s|^2}$ at $p$ in the
direction $h$ gives $h=0$, since $|p|=1$ and $p\cdot h=0$. This is
a contradiction.
\end{proof}

\section{Proof of Proposition~\ref{prop-main}}\label{sec-rescale}

By Proposition~\ref{prop-planes}, we need to consider pairs of
points approaching the same plane in \eqref{planes}. We first observe
that it suffices to consider the plane $\eta=0$.

Indeed, with $E=\operatorname{diag}(1,-1)$ as in Section~\ref{sec-leading},
let
$$
 U(\xi,\eta):=(-\eta,\xi),\qquad
 V(\xi,\eta):=\frac1{\sqrt2}\big(E(\xi+\eta),E(\xi-\eta)\big).
$$
Both maps are orthogonal. Under $U$ and $V$, respectively,
$(\alpha,\beta,\gamma)$ becomes $(-\alpha,-\beta,\gamma)$ and
$(\beta,\alpha,\gamma)$. For the last component under $V$, we used
$\det E=-1$ and $\det(\xi+\eta,\xi-\eta)=-2\det(\xi,\eta)$.
In particular, $G_0,G$ and $Q$ are invariant under both maps. Thus
for $W=I,U,V,UV$ we have, by \eqref{eq-H},
$$
 W\cT=\cT,\qquad H(Wx)=WH(x)W^T,\quad\text{and}\quad
 d(Wp,Wq)=d(p,q).
$$
The maps $I,U,V,UV$ take the planes $\eta=0$, $\xi=0$, $\eta=\xi$,
$\eta=-\xi$, respectively, to $\eta=0$.

\subsection{Rescaling near \texorpdfstring{$\{\eta=0\}$}{eta=0}}

Write $\eta=s_1\xi+s_2J_0\xi$ and $\tau=|s|^2$ as in
Section~\ref{sec-leading}. Then $|x|^2=|\xi|^2(1+\tau)$,
$\alpha=(1-\tau)/(1+\tau)$ and $(\beta,\gamma)=2s/(1+\tau)$.
In particular $\Psi=\tau\,a(s)$, where
\[
 a(s)=\frac{4}{(1+\tau)^2}\left(1-\frac{4s_1^2}{(1+\tau)^2}\right),
 \qquad a(0)=4 .
\]
We subtract $P$ since a quadratic polynomial makes no contribution
to a difference of Hessians. By \eqref{def-g},
\[
 \frac{G(x)-P(x)}{|\xi|^2}
 =-\frac{4s_1 \tau}{1+\tau}
   +\left(s_1\frac{1-\tau}{1+\tau}-s_2\right)\tau\,a(s)
     \frac{\log(\delta+\tau\,a(s))}{\log\delta}.
\]
Indeed $|x|^2\beta=2|\xi|^2s_1$ and $|x|^2\gamma=2|\xi|^2s_2$.
For fixed $\delta$ the cubic term of the right hand side at $s=0$ is
\[
 -4s_1|s|^2+4(s_1-s_2)|s|^2=-4s_2|s|^2 .
\]
Thus the second term in \eqref{def-g} replaces $-4s_1|s|^2$ by
$-4s_2|s|^2$. The sign of the coefficient of $s_2|s|^2$ will be used
in the proof of Lemma~\ref{lem-model}.

The change of variables $T_\rho(\xi,\eta)=(\xi,\rho\eta)$ replaces $s$
by $\rho s$. Since the leading term above is cubic, we divide by $\rho^3$.
For $\rho>0$ let
\begin{equation}\label{eq-rescale}
 f_\rho(x):=
 \frac{G(T_\rho x)-\rho P(x)}{\rho^3}
 +\frac{\delta}{\rho^2}Q(x)\log |T_\rho x|^2 .
\end{equation}
Here we have suppressed the dependence on $\delta$.
Since $Q(T_\rho x)=\rho Q(x)$, by \eqref{eq-H} and the chain rule,
\begin{equation}\label{eq-change}
 D^2 f_\rho(x)=
 \rho^{-3}T_\rho^T H(T_\rho x)T_\rho-2\rho^{-2}K .
\end{equation}
Here we identify $T_\rho$ with its matrix. We take $\rho\ge\sqrt\delta$
so that the coefficient $\delta/\rho^2$ stays bounded.

\begin{lemma}\label{lem-limit}
As $\delta\downarrow0$, $H$ converges uniformly to $D^2G_0$ on $\Sph^3$
and in $C^1$ on compact subsets of the complement of the four planes
in \eqref{planes}.

Suppose $\delta\downarrow0$, $\rho\downarrow0$ and $\rho\ge\sqrt\delta$.
After passing to a subsequence, write
$$
 \mu=\lim\frac{\delta}{\rho^2} \quad \text{and}\quad
 \lambda=\lim\frac{\log\rho^2}{\log\delta}.
$$
Then $0\le\mu,\lambda\le1$, and $\mu>0$ implies $\lambda=1$. Moreover,
\begin{equation}\label{eq-limit}
 f_\rho(x)\longrightarrow f(x)=|\xi|^2(v\cdot s)|s|^2+
             \mu Q(x)\log|\xi|^2,\qquad
 v=-4(1-\lambda,\lambda).
\end{equation}
The convergence is in $C^2$ on compact subsets of $\{\xi\ne0\}$.
It is in $C^3$ there if $\mu>0$, and in $C^3$ on compact subsets of
$\{\xi\ne0,\ \eta\ne0\}$ if $\mu=0$.
\end{lemma}

\begin{proof}
We prove \eqref{eq-limit} first. Both ratios lie in $[0,1]$ for
$\delta\le\rho^2\le1$, so there is a subsequence on which both converge.
If $\mu>0$, then $\log(\delta/\rho^2)$ is bounded. Dividing it by
$\log\delta$ gives $1-\lambda=0$ in the limit.

Substituting $\rho s$ for $s$ in the formula for $G-P$ above gives
\begin{align*}
 \frac{f_\rho(x)}{|\xi|^2}
 &=-\frac{4s_1\tau}{1+\rho^2\tau}
 +U_\rho(s)\left(\frac{\log\rho^2}{\log\delta}
                 +\frac{\log b_\rho(s)}{\log\delta}\right)\\
 &\quad+2\frac{\delta}{\rho^2}s_2\log\big(|\xi|^2(1+\rho^2\tau)\big),
\end{align*}
where $\tau=|s|^2$ and
$$
 U_\rho(s):=\left(s_1\frac{1-\rho^2\tau}{1+\rho^2\tau}-s_2\right)\tau a(\rho s),
 \qquad b_\rho(s):=\frac{\delta}{\rho^2}+\tau a(\rho s).
$$
All terms except $U_\rho\log b_\rho/\log\delta$ converge in $C^3$ on
compact subsets of $\{\xi\ne0\}$, since $s$ is smooth there and
$a(0)=4$. Their sum tends to
$$
 -4s_1\tau+4\lambda(s_1-s_2)\tau+2\mu s_2\log|\xi|^2
 =(v\cdot s)|s|^2+2\mu s_2\log|\xi|^2.
$$
On compact subsets of $\{\mu+|s|^2>0\}$, $b_\rho\to\mu+4|s|^2>0$
in $C^3$. Thus $U_\rho\log b_\rho/\log\delta\to0$ in $C^3$ there.

It remains to prove the $C^2$ convergence near $s=0$ if $\mu=0$.
We give an estimate valid for $\sqrt\delta\le\rho\le1$. On $|s|\le1/4$
the function $a(\rho s)$ is bounded above and below by positive
constants, and its first two derivatives are uniformly bounded.
Indeed, in the formula for $a$ the second factor is at least $3/4$.
By the product rule,
$$
 |D^jU_\rho|\le C|s|^{3-j}\quad (j=0,1,2),\qquad
 c|s|^2\le b_\rho\le C,\quad |Db_\rho|\le C|s|,\quad
 \norm{D^2 b_\rho}\le C.
$$
Here the derivatives are taken in $s$. It follows by differentiating
$\log b_\rho$ that for $0<|s|\le1/4$,
$$
 |\log b_\rho|\le C(1+|\log|s||),\qquad
 |D\log b_\rho|\le C|s|^{-1},\qquad
 \norm{D^2\log b_\rho}\le C|s|^{-2}.
$$
Consequently, for $j=0,1,2$,
$$
 |D^j(U_\rho\log b_\rho)|\le C|s|^{3-j}(1+|\log|s||)\le C.
$$
The last bound holds at $0$ by continuity. Dividing by $|\log\delta|$
gives the desired convergence. Since $s$ and its derivatives are
bounded on compact subsets of $\{\xi\ne0\}$, this proves
\eqref{eq-limit} with the asserted convergence in $(\xi,\eta)$.

Finally, by \eqref{def-g}, $G-G_0\to0$ in $C^3$ on compact sets
disjoint from the four planes, since $\Psi$ has a positive lower
bound on each such set. Near $\eta=0$ we have
$$
 G-G_0=|\xi|^2 U_1(s)\frac{\log b_1(s)}{\log\delta}.
$$
The estimate just proved with $\rho=1$ gives convergence to $0$
in $C^2$ on $\{1/2\le|x|\le2,\ |s|\le1/4\}$, since $|\xi|$ is bounded
away from $0$ there. The same holds near the other three planes by
the orthogonal transformations above. The remaining term in
\eqref{eq-H} tends to $0$ in $C^1$ on the annulus because of the
factor $\delta$. This proves the first assertion.
\end{proof}

\subsection{The Hessian of the limit}

Let $\Sigma:=\{(\xi,\eta)\in\R^4\mid |\xi|=1\}$. For $x\in\Sigma$
we write $x=(e,Se)$ as in Section~\ref{sec-leading}. The Hessian
in the following lemma is taken in all four variables.

\begin{lemma}\label{lem-model}
Let $f$ be given by \eqref{eq-limit}. Suppose that
$z^T\Delta(D^2f)z\ge0$ for every $z\in\cT$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\Delta W=W(x)-W(y)$, $x,y\in\Sigma$, $x\ne\pm y$, then
$\mu=0$ and $s(x)=s(y)=0$.
\item If $\Delta W=D_hW(x)$, $x=(\xi,\eta)\in\Sigma$,
$h=(h_1,h_2)\ne0$ and $\xi\cdot h_1=0$, then $\mu=0$ and $s(x)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose, by contradiction, that $\mu+|s|^2>0$ at least at one
of $x,y$ in (i), or at $x$ in (ii).
Apply Lemma~\ref{lem-calc} to the first term of $f$, with $g(s)=(v\cdot s)|s|^2$.
Then $Dg=|s|^2v+2(v\cdot s)s$ and
$\frac12D^2g=v\otimes s+s\otimes v+(v\cdot s)I$. By \eqref{eq-product} we have
$\kappa=2v\cdot s$ and $L=[v]SE$. Since $Dg\cdot s=3g$ and $\kappa|s|^2=2g$, the entry
$A_{11}$ in \eqref{eq-A} vanishes. Also $ES=S^TE$ and $SS^T=|s|^2I$, so
$SES=|s|^2 E$. By \eqref{eq-A} and \eqref{eq-B} the entries we need are
\begin{equation}\label{eq-cubic}
 \begin{split}
 A_{11}=0,\qquad &A_{22}=2v\cdot s,\qquad B_{22}=R^2[v]SE,\\
 &B_{12}=-|s|^2 R^2[v]E,\qquad B_{11}=-B_{12}S ,
 \end{split}
\end{equation}
where $R=[e]$.

We now compute the contribution of $\mu Q\log|\xi|^2$.
Let $w=(w_1,w_2):=R^T\zeta$. As in Lemma~\ref{lem-calc}, a prime
denotes differentiation in the direction $z=(a\zeta,b\zeta)$.
Since $\xi=|\xi|Re_1$, $\eta=|\xi|Rs$ and $\det R=1$, we have
$Q=2|\xi|^2s_2$, $Q''=4ab\det(\zeta,\zeta)=0$, and
$$
 Q'=2a\det(\zeta,\eta)+2b\det(\xi,\zeta)
    =2|\xi|\big(as_2w_1+(b-as_1)w_2\big).
$$
Also $(\log|\xi|^2)'=2aw_1/|\xi|$ and
$(\log|\xi|^2)''=2a^2(|\zeta|^2-2w_1^2)/|\xi|^2$. It follows that
$$
 \tfrac12(\mu Q\log|\xi|^2)''
 =2\mu a^2s_2|\zeta|^2+4\mu a(b-as_1)w_1w_2,
$$
since the two terms in $a^2s_2w_1^2$ cancel. Recall that $J_0=R_{\pi/2}$. We have
$J_0E=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ and
$2w_1w_2=\zeta^TRJ_0ER^T\zeta=\zeta^TR^2J_0E\zeta$, using $ER^T=RE$ and $RJ_0=J_0R$.
This last matrix is symmetric and trace-free. Thus the logarithmic term adds
$2\mu s_2$ to $A_{11}$, $-2\mu s_1R^2J_0E$ to $B_{11}$ and
$\mu R^2J_0E$ to $B_{12}$, the coefficient of $2ab$ in the trace-free
part. It has no $b^2$ term.
Adding to \eqref{eq-cubic} gives the following entries for $f$,
\begin{equation}\label{eq-recover}
 \begin{split}
 A_{11}&=2\mu s_2,\qquad A_{22}=2v\cdot s,\\
 B_{12}&=R^2\big(\mu J_0-|s|^2[v]\big)E,\qquad B_{22}=R^2[v]SE .
 \end{split}
\end{equation}

By the hypothesis of the lemma and \eqref{eq-decompose} we have
$\Delta A\ge0$. We claim that $\Delta A_{11}=0$. This is clear if
$\mu=0$. If $\mu>0$, then $\lambda=1$ and $v=-4e_2$. Hence
both $2\mu\Delta s_2$ and $-8\Delta s_2$ are nonnegative, so they
both vanish. Thus by \eqref{eq-row} we always have
$\Delta B_{11}=\Delta B_{12}=0$.

Since $v=-4e_2$ when $\mu>0$, we have $\mu J_0=-(\mu/4)[v]$
in either case. By \eqref{eq-recover},
$$
 B_{12}=-\big(|s|^2+\mu/4\big)R^2[v]E,\qquad
 \norm{B_{12}}=\sqrt2\,|v|\big(|s|^2+\mu/4\big).
$$
Here we used $[v]^T[v]=|v|^2I$. Since $v\ne0$, by our assumption
$B_{12}$ is invertible at $x$ in (ii). In (i) it is invertible
at one of $x,y$ and hence at both since $\Delta B_{12}=0$. Thus
$$
 R^2=-\frac{\sqrt2\,|v|}{\norm{B_{12}}}B_{12}([v]E)^{-1}.
$$
If $\mu=0$, we have $S=-B_{12}^{-1}B_{11}$ by \eqref{eq-cubic}.
If $\mu>0$, the two diagonal entries of $\Delta A\ge0$ vanish, so
$\Delta A=0$. By \eqref{eq-allzero}, $\Delta B_{22}=0$. In this
case $S=(R^2[v])^{-1}B_{22}E$ by \eqref{eq-recover}.

In (i) these formulas give $S(x)=S(y)$ and $R^2(x)=R^2(y)$.
It follows that $x=\pm y$. In (ii), differentiating the same formulas
gives $D_h(R^2)(x)=D_hS(x)=0$, and thus $D_he(x)=0$. Since
$|\xi|=1$ and $\xi\cdot h_1=0$, we have $h_1=D_he(x)=0$. By
$\eta=S\xi$, $h_2=(D_hS)\xi+Sh_1=0$. Both cases lead to a contradiction.
\end{proof}

\subsection{Completion of the proof}

\begin{proof}[Proof of Proposition~\ref{prop-main}]
Suppose, by contradiction, that there is a sequence $\delta_j\downarrow0$
for which no $c_{\delta_j}>0$ satisfies the conclusion of the proposition.
Denote by $H_j$ the matrix in \eqref{eq-H} with $\delta=\delta_j$.
Taking $c_{\delta_j}=\delta_j^2$ in \eqref{eq-main}, we can find
$q_j,p_j\in\Sph^3$, $q_j\ne\pm p_j$, such that
$z^T(H_j(q_j)-H_j(p_j))z<\delta_j^2d(p_j,q_j)$ for every unit vector
$z\in\cT$. Thus
\begin{equation}\label{eq-bad}
 z^T\big(H_j(p_j)-H_j(q_j)\big)z
 \ge-\delta_j^2d(p_j,q_j)|z|^2\qquad\text{for every }z\in\cT.
\end{equation}
Since $H_j$ is even, we may assume that $p_j\cdot q_j\ge0$, so that
$d(p_j,q_j)=|p_j-q_j|$. Passing to a subsequence, let $p_j\to p$
and $q_j\to q$.

We will use the following fact twice. Let $x_j\ne y_j$, $x_j,y_j\to x$
and $h_j:=(x_j-y_j)/|x_j-y_j|\to h$. If $W_j\to W$ in $C^1$ on a
closed ball centered at $x$, then
\begin{equation}\label{eq-sec}
 \frac{W_j(x_j)-W_j(y_j)}{|x_j-y_j|}
 =\int_0^1 D_{h_j}W_j\big(y_j+s(x_j-y_j)\big)\,ds
 \longrightarrow D_h W(x).
\end{equation}
Indeed, $y_j+s(x_j-y_j)\to x$ uniformly for $0\le s\le1$. Thus the
integrand converges uniformly to $D_hW(x)$.

We first show that $p,q$ lie in the same plane in \eqref{planes}.
If $p\ne q$, then $p\ne\pm q$ since $p\cdot q\ge0$. By
Lemma~\ref{lem-limit}, letting $j\to\infty$ in \eqref{eq-bad} gives
\eqref{eq-onesign} with $\Delta W=W(p)-W(q)$. The assertion follows
from Proposition~\ref{prop-planes}(i). Suppose now that $p=q$ and
$p$ does not belong to any of the four planes. Then $H_j\to D^2G_0$
in $C^1$ on a closed ball centered at $p$. Passing to a subsequence,
let $(p_j-q_j)/|p_j-q_j|\to h$. We have $|h|=1$ and $p\cdot h=0$
since $(p_j+q_j)\cdot(p_j-q_j)=0$. Dividing \eqref{eq-bad} by
$|p_j-q_j|$ and using \eqref{eq-sec}, we obtain \eqref{eq-onesign}
with $\Delta W=D_hW(p)$, contradicting Proposition~\ref{prop-planes}(ii).

Applying the same orthogonal transformation from the beginning of this
section to $p_j,q_j$ and $z$ preserves \eqref{eq-bad}. We may thus
assume $p,q\in\{\eta=0\}$. Write $p_j=(\xi_j,\eta_j)$ and
$q_j=(\tilde\xi_j,\tilde\eta_j)$. For large $j$, let
\[
 \rho_j:=\max\left\{\frac{|\eta_j|}{|\xi_j|},
         \frac{|\tilde\eta_j|}{|\tilde\xi_j|},\sqrt{\delta_j}\right\},
 \quad x_j:=\frac{(\xi_j,\eta_j/\rho_j)}{|\xi_j|},\quad
 y_j:=\frac{(\tilde\xi_j,\tilde\eta_j/\rho_j)}{|\tilde\xi_j|}.
\]
Then $\rho_j\to0$ and $x_j,y_j\in\Sigma\cap\{|\eta|\le1\}$.
Replacing $y_j$ by $-y_j$ if necessary, we may assume $x_j\cdot y_j\ge0$.
Let $T_j:=T_{\rho_j}$ and $d_j:=|x_j-y_j|$. We have
\[
 0<d(p_j,q_j)\le |T_jx_j-T_jy_j|\le d_j .
\]
Indeed, $T_jx_j=p_j/|\xi_j|$ and $T_jy_j=\pm q_j/|\tilde\xi_j|$.
For $a,b\ge1$,
$|ap_j\pm bq_j|^2=(a-b)^2+ab|p_j\pm q_j|^2\ge d(p_j,q_j)^2$.
Also $|T_jz|\le|z|$ since $\rho_j\le1$.

Let $f_j$ be given by \eqref{eq-rescale} with $\rho=\rho_j$,
$\delta=\delta_j$. For $z=(a\zeta,b\zeta)\in\cT$, we have
$T_jz=(a\zeta,\rho_jb\zeta)\in\cT$. Thus $(T_jz)^TJ(T_jz)=0$.
By \eqref{scale-H}, the evenness of $H_j$ and \eqref{eq-change},
\begin{equation}\label{eq-scaled}
\begin{split}
 z^T\big(D^2f_j(x_j)-D^2f_j(y_j)\big)z
 &=\rho_j^{-3}(T_jz)^T\big(H_j(p_j)-H_j(q_j)\big)T_jz\\
 &\ge-\sqrt{\delta_j}\,d_j|z|^2 .
\end{split}
\end{equation}
Here we used \eqref{eq-bad}, $|T_jz|\le|z|$ and
$\delta_j^2/\rho_j^3\le\sqrt{\delta_j}$.

Passing to a subsequence as in Lemma~\ref{lem-limit}, let $x_j\to x$
and $y_j\to y$. Then $x,y\in\Sigma$ and $x\cdot y\ge0$. We note that
\begin{equation}\label{eq-eta-limit}
 \mu=0\quad\Longrightarrow\quad\max\{|s(x)|,|s(y)|\}=1.
\end{equation}
Indeed, in this case $\delta_j/\rho_j^2\to0$, so $\rho_j>\sqrt{\delta_j}$
for large $j$. By the choice of $\rho_j$, $\max\{|s(x_j)|,|s(y_j)|\}=1$.

\smallskip
\noindent\emph{Case 1.} $x\ne y$. Then $x\ne\pm y$. By the $C^2$
convergence in Lemma~\ref{lem-limit}, letting $j\to\infty$ in
\eqref{eq-scaled} gives
\[
 z^T\big(D^2f(x)-D^2f(y)\big)z\ge0\qquad\text{for every }z\in\cT .
\]
By Lemma~\ref{lem-model}(i), $\mu=0$ and $s(x)=s(y)=0$,
contradicting \eqref{eq-eta-limit}.

\smallskip
\noindent\emph{Case 2.} $x=y$. Write $x=(\xi,\eta)$. If $\mu=0$,
then $|\eta|=1$ by \eqref{eq-eta-limit}. Thus in either case
$\mu=0$ or $\mu>0$, $f_j\to f$ in $C^3$ on a closed ball centered at
$x$ by Lemma~\ref{lem-limit}. Passing to a subsequence, let
$(x_j-y_j)/d_j\to h=(h_1,h_2)$. We have $|h|=1$ and $\xi\cdot h_1=0$,
since the first two components of $x_j$ and of $y_j$ have norm one.
Dividing \eqref{eq-scaled} by $d_j$ and using \eqref{eq-sec}, we obtain
\[
 z^T D_h(D^2f)(x)z\ge0\qquad\text{for every }z\in\cT .
\]
By Lemma~\ref{lem-model}(ii), $\mu=0$ and $s(x)=0$, again
contradicting \eqref{eq-eta-limit}.
\end{proof}

\section{Proof of Theorem~\ref{main-thm}}\label{sec-proof}

\subsection{Construction of a smooth uniformly elliptic operator}
We first give a sufficient condition for a compact set in $\Sym(n)$
to be contained in the zero set of a smooth uniformly elliptic operator.
On $\Sym(n)$, we use the inner product $\langle A,B\rangle=\tr(AB)$.

\begin{lemma}\label{lem-smooth}
Let $S\subset\Sym(n)$ be nonempty and compact. Assume that
\begin{equation}\label{eq-support}
 \lambda_1(X-Y)\ge c\norm{X-Y}\qquad\text{for all }X,Y\in S
\end{equation}
for some $c>0$. Then a uniformly elliptic operator vanishing on $S$
is given by
\begin{equation}\label{eq-explicit}
 F(M)=\min_{Y\in S}\left\{\tr(M-Y)+\frac{\sqrt n}{c}\lambda_1(M-Y)\right\}.
\end{equation}
Suppose in addition that for every $Y\in S$ there exist a neighborhood
$U_Y$ of $Y$ and a smooth map $p_Y:U_Y\to\Sym(n)$ such that
$$
 p_Y(U_Y)\subset S,\quad\text{and}\quad p_Y(X)=X
 \quad\text{for all }X\in U_Y\cap S.
$$
Then there exists a smooth uniformly elliptic operator vanishing on $S$.
In both assertions the ellipticity constants depend only on $n$ and $c$.
\end{lemma}

\begin{proof}
For $M\in S$ each term in \eqref{eq-explicit} is nonnegative by
$|\tr(M-Y)|\le\sqrt n\norm{M-Y}$, and the term with $Y=M$ vanishes.
For $N\ge0$, we have $M-Y\le M+N-Y\le M-Y+(\tr N)I$. Thus
\[
 0\le\lambda_1(M+N-Y)-\lambda_1(M-Y)\le\tr N.
\]
Consequently for each $Y\in S$, the function of $M$ in braces in
\eqref{eq-explicit} satisfies \eqref{eq-ellipticity} with $\lambda=1$
and $\Lambda=1+\sqrt n/c$. Taking the minimum over $Y\in S$ preserves
both inequalities. The minimum is attained since $S$ is compact.

We now prove the second assertion. We first construct the operator
near $S$, then extend it to $\Sym(n)$ and smooth it away from $S$.

\smallskip
\noindent\emph{Step 1. A smooth function near $S$.}
Let $L:=3+(2\sqrt n+1)/c$ and
$\cB:=\{A\in\Sym(n)\mid 2I\le A\le (L-1)I\}$. Then
\begin{equation}\label{eq-strong}
 \max_{A\in\cB}\langle A,X-Y\rangle\ge\norm{X-Y}
 \quad \text{for }X,Y\in S.
\end{equation}
Indeed, let $e$ be a unit eigenvector of $X-Y$ corresponding to
$\lambda_1(X-Y)$. Taking $A=2I+(L-3)ee^T\in\cB$ gives
$$
 \langle A,X-Y\rangle=2\tr(X-Y)+(L-3)\lambda_1(X-Y)
 \ge\big(-2\sqrt n+(L-3)c\big)\norm{X-Y}=\norm{X-Y}.
$$

Fix $Y\in S$ and let $V$ be the range of $Dp_Y(Y)$. We claim that
$\cB\cap V^\perp\ne\emptyset$. Indeed, for $v=Dp_Y(Y)[Z]$, apply \eqref{eq-strong} with $X=p_Y(Y+sZ)$, divide by $s>0$ and let
$s\downarrow0$. We obtain
$\max_{A\in\cB}\langle A,v\rangle\ge\norm v$ for every $v\in V$.
The limit passes through the maximum since $\norm A\le\sqrt n L$
uniformly on $\cB$.

Let $\pi$ be the orthogonal projection onto $V$. Choose
$v\in\pi(\cB)$ of minimum norm. Since $\pi(\cB)$ is convex, for each
$A\in\cB$ the function $s\mapsto\norm{v+s(\pi A-v)}^2$ assumes its
minimum on $[0,1]$ at $s=0$. Differentiating at $0$ gives
$\langle v,A\rangle=\langle v,\pi A\rangle\ge\norm v^2$. It follows that
\[
 \norm v\le\max_{A\in\cB}\langle A,-v\rangle\le-\norm v^2.
\]
Thus $v=0$, proving the claim.

Choose $A_Y\in\cB\cap V^\perp$ and let
$g_Y(M):=\langle A_Y,M-p_Y(M)\rangle$ near $Y$. Then $g_Y=0$ on $S$
near $Y$, and
$Dg_Y(Y)[Z]=\langle A_Y,Z-Dp_Y(Y)[Z]\rangle=\langle A_Y,Z\rangle$.
Since $\nabla g_Y(Y)=A_Y$, on a sufficiently small ball centered at
$Y$ we have $(3/2)I\le\nabla g_Y\le(L-1/2)I$.
By compactness, there are finitely many such balls $B_{r_i}(Y_i)$
with $S\subset\bigcup_i B_{r_i/2}(Y_i)$. Let
$\beta_i(M):=b(9r_i^2/16-\norm{M-Y_i}^2)$, where $b(s)=e^{-1/s}$
for $s>0$ and $b(s)=0$ for $s\le0$. Then $\beta_i$ is smooth since
all derivatives of $e^{-1/s}$ tend to zero as $s\downarrow0$.
Moreover, $\beta_i>0$ on $B_{r_i/2}(Y_i)$ and $\beta_i=0$ outside
$B_{3r_i/4}(Y_i)$.

In a neighborhood of $S$ let $g:=\sum_i\beta_i g_{Y_i}/\sum_i\beta_i$,
where $\beta_i g_{Y_i}$ is extended by zero outside the $i$-th ball.
For $X\in S$, $g_{Y_i}(X)=0$ whenever $X$ belongs to the $i$-th ball.
Differentiating the quotient gives
$$
 g(X)=0 \quad\text{and} \quad
 \nabla g(X)=\frac{\sum_{i:\,\beta_i(X)>0}\beta_i(X)\nabla g_{Y_i}(X)}
                   {\sum_i\beta_i(X)} .
$$
Thus $(3/2)I\le\nabla g\le(L-1/2)I$ on $S$. By continuity there is
an open neighborhood $U$ of $S$ on which $I\le\nabla g\le LI$.

\smallskip
\noindent\emph{Step 2. Extension to $\Sym(n)$.}
Let $\mathcal P(Z):=\max_{I\le A\le LI}\langle A,Z\rangle$.
Each of these linear functions is Lipschitz with constant $\sqrt n L$
since $\norm A\le\sqrt n L$, and its increment on adding $N\ge0$ is
between $\tr N$ and $L\tr N$. The maximum has the same bounds.

For sufficiently small $a>0$, the compact set
$K_a:=\{M\mid\min_{Y\in S}\norm{M-Y}\le a\}$ lies in $U$ and
\begin{equation}\label{eq-near}
 g(X)-g(Y)\le\mathcal P(X-Y)\quad \text{for }X,Y\in K_a.
\end{equation}
The inclusion follows from compactness of $S$ and openness of $U$.
If \eqref{eq-near} fails for arbitrarily small $a>0$, there exist $a_j\downarrow0$ and
$X_j,Y_j\in K_{a_j}$ such that
$g(X_j)-g(Y_j)>\mathcal P(X_j-Y_j)$. By compactness of $K_1$,
passing to a subsequence we may assume $X_j\to X$, $Y_j\to Y$ with
$X,Y\in S$. Since $\cB\subset\{A\mid I\le A\le LI\}$, by
\eqref{eq-strong} we have
\[
 0=g(X)-g(Y)\ge\mathcal P(X-Y)\ge\norm{X-Y}.
\]
Thus $X=Y$. For large $j$, the segment joining $X_j$ and $Y_j$ lies
in a ball centered at $X$ and contained in $U$. Hence
\[
 g(X_j)-g(Y_j)
 =\int_0^1\langle\nabla g(Y_j+s(X_j-Y_j)),X_j-Y_j\rangle\,ds
 \le\mathcal P(X_j-Y_j),
\]
a contradiction.

Fix such an $a$ and let
\[
 f(M):=\min_{Y\in K_a}\{g(Y)+\mathcal P(M-Y)\}.
\]
The minimum exists by compactness and continuity. For $M\in K_a$,
\eqref{eq-near} bounds every term below by $g(M)$, and $Y=M$ gives
equality. Thus $f=g$ on $K_a$. Taking the minimum preserves the
Lipschitz and ellipticity bounds of $\mathcal P$.

\smallskip
\noindent\emph{Step 3. Smoothing away from $S$.}
Choose a smooth function $\chi$, $0\le\chi\le1$, equal to one near $S$
and supported in the interior of $K_a$. To construct it, take finitely
many balls with closures in that interior whose half balls cover $S$,
and sum the corresponding functions $\beta_i$ of Step 1. The sum has
a positive minimum $c_0$ on $S$. Compose it with
$s\mapsto b(s)/(b(s)+b(c_0/2-s))$, which is zero for $s\le0$ and
one for $s\ge c_0/2$.

Choose an orthonormal basis of $\Sym(n)$ and let $dZ$ be Lebesgue
measure in these coordinates. Let $\varphi(Z)$ be a positive constant
times $b(1-\norm Z^2)$ with $\int\varphi\,dZ=1$. For $\tau>0$, let
\begin{equation}\label{variable-smoothing}
 \rho(M):=\tau(1-\chi(M))\quad \text{and}\quad
 F(M):=\int_{\Sym(n)} f\big(M-\rho(M)Z\big)\varphi(Z)\,dZ.
\end{equation}
Then $F=g$ near $S$. We claim that $F$ is smooth. Indeed, where
$\rho(M)>0$, changing variables to $W=M-\rho(M)Z$ gives
$$
 F(M)=\int_{\Sym(n)} f(W)\rho(M)^{-n(n+1)/2}
 \varphi\left(\frac{M-W}{\rho(M)}\right)dW.
$$
The kernel is smooth and its support in $W$ is locally bounded in $M$.
Where $\rho(M)=0$, $M$ belongs to the interior of $K_a$. For $M'$ near
$M$ and $\norm Z\le1$, $M'-\rho(M')Z$ also belongs to the interior of
$K_a$, where $f=g$ is smooth. In this case we differentiate
\eqref{variable-smoothing} under the integral sign.

Finally, let $N\ge0$. Keeping the radius $\rho(M)$ fixed, we have
$$
 \tr N\le\int_{\Sym(n)} f\big(M+N-\rho(M)Z\big)\varphi(Z)\,dZ-F(M)
 \le L\tr N.
$$
Replacing $\rho(M)$ by $\rho(M+N)$ in the integral changes it by at most
$$
 \sqrt n L|\rho(M+N)-\rho(M)|
 \le\sqrt n L\,\tau\sup\norm{\nabla\chi}\,\tr N.
$$
Here we used $\norm Z\le1$ on the support of $\varphi$ and
$\norm N\le\tr N$. Taking $\tau$ sufficiently small gives
\eqref{eq-ellipticity} with $\lambda=1/2$ and $\Lambda=L+1/2$.
\end{proof}

\subsection{The equation at the origin}

\begin{lemma}\label{lem-visc}
Let $F:\Sym(n)\to\R$ be uniformly elliptic. Suppose that
$f\in C^1(B_1)\cap C^2(B_1\setminus\{0\})$ solves $F(D^2f)=0$
in $B_1\setminus\{0\}$.
Then it is a viscosity solution in $B_1$.
\end{lemma}
\begin{proof}
Let $\phi\in C^2$ touch $f$ from above at $0$. Choose $0<R<1$
such that $f\le\phi$ on $\overline B_R$. For $0<s<R$ let $x_s$ maximize
$f(x)-\phi(x)-s|x|^2-s^2x_1$ on $\overline B_R$.
The value at $0$ is $0$ and the boundary values are at most
$-sR^2+s^2R<0$. Also $x_s\ne0$, since $Df(0)=D\phi(0)$ and the
perturbed function has first partial derivative $-s^2$ there. At the
maximum, $s|x_s|^2\le s^2|x_s|$, so $0<|x_s|\le s$.
The second derivative test at $x_s$ and \eqref{eq-ellipticity} give
\[
 0=F(D^2f(x_s))\le F(D^2\phi(x_s)+2sI).
\]
By \eqref{eq-ellipticity}, $F$ is Lipschitz continuous. Indeed,
$M-\norm N I\le M+N\le M+\norm N I$ implies
$|F(M+N)-F(M)|\le n\Lambda\norm N$ for every $N\in\Sym(n)$.
Letting $s\downarrow0$ gives $F(D^2\phi(0))\ge0$. If $\phi$ touches
$f$ from below, apply the same argument to $-f,-\phi$ and the
uniformly elliptic operator $M\mapsto-F(-M)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main-thm}]
Choose $\delta$ as in Proposition~\ref{prop-main} and $t$ as in
Section~\ref{sec-compare}. Let $u=u_t$ and $S=\cH\cup\{0\}$, with
$\cH$ given in \eqref{def-A}. This set is compact since the parameter
set in \eqref{def-A} is compact and the map is continuous. We proved
\eqref{eq-support} for $S$ at the end of Section~\ref{sec-compare}.

It remains to construct the maps in Lemma~\ref{lem-smooth}. Since $0$
is isolated in $S$, we can take $p_0\equiv0$ near $0$. Let
$Y=A(\theta,p)\in\cH$. For $\phi\in\R$ and $v\in p^\perp$, let
$$
 q(v):=\frac{p+v}{|p+v|} \quad \text{and}\quad B(\phi,v):=A(\phi,q(v)).
$$
Since $|p+v|^2=1+|v|^2$, we have $q(0)=p$ and $Dq(0)[w]=w$
for $w\in p^\perp$. By \eqref{eq-both}, for $a\in\R$ and $w\in p^\perp$,
$$
 \norm{DB(\theta,0)[a,w]}
 =\lim_{s\to0}\frac{\norm{B(\theta+sa,sw)-Y}}{|s|}
 \ge c'(|a|+t|w|).
$$
Here $d(p,q(sw))=|p-q(sw)|$ since $p\cdot q(sw)>0$.

Thus $DB(\theta,0)$ has rank four. Choosing four linearly independent
rows of its matrix gives a projection $\pi:\Sym(4)\to\R^4$ onto
four entries such that $D(\pi\circ B)(\theta,0)$ is invertible.
By the inverse function theorem, $\pi\circ B$ has a smooth local inverse
near $\pi Y$. For $M$ near $Y$, let
$$
 p_Y(M):=B\big((\pi\circ B)^{-1}(\pi M)\big).
$$
Then $p_Y(M)\in\cH$. If $M=A(\phi,q)$, we may assume
$|\phi-\theta|\le\pi$ and $p\cdot q\ge0$. By \eqref{eq-both},
$|\phi-\theta|+t|p-q|\le(c')^{-1}\norm{M-Y}$.
Thus for $M$ sufficiently close to $Y$ we have $p\cdot q>0$ and
$q=q(v)$ with $v=q/(p\cdot q)-p$ close to $0$. In particular,
$(\phi,v)$ lies in the neighborhood of $(\theta,0)$ on which
$\pi\circ B$ is invertible. Hence $p_Y(M)=B(\phi,v)=M$.

Lemma~\ref{lem-smooth} now gives a smooth uniformly elliptic $F$ vanishing
on $S$. Thus $F(0)=0$ and $F(D^2u)=0$ in $\R^4\setminus\{0\}$.
Since $u\in C^{1,1}(\R^4)$, the conclusion follows from
Lemma~\ref{lem-visc} and \eqref{eq-rotation} with $\delta_0=2\delta t$.
\end{proof}

\section{Two further examples}\label{sec-more}

We outline the proofs of Theorems~\ref{thm-log} and~\ref{thm-power}.
In both cases we fix $\delta>0$ sufficiently small in \eqref{def-g},
define $u$ on $\R^4$ with $u(0)=0$, and apply Lemma~\ref{lem-visc}
at $0$.

\smallskip
\noindent\emph{Theorem~\ref{thm-log}.}
For $x\ne0$, let
$$
 u(x):=\left.\frac{d}{dt}u_t(x)\right|_{t=0}
       =G(x)+\delta Q(x)\log|x|^2.
$$
For $0<r=|x|\le1$ we have
$|Du(x)|+r\norm{D^2u(x)}\le Cr(1+|\log r|)$.
For $x,y\in B_1$, let $d=|x-y|>0$. If $\min\{|x|,|y|\}\le2d$, then
$|x|,|y|\le3d$. Otherwise the segment joining $x$ and $y$ lies outside
$B_d$. Using the estimate for $Du$ in the first case and integrating
$D^2u$ in the second, we obtain $|Du(x)-Du(y)|\le C_\nu d^\nu$ for
every $0<\nu<1$. For $Q(p)\ne0$, $u(rp)/r^2$ is unbounded as
$r\downarrow0$, so $Du$ cannot be Lipschitz near $0$.

By \eqref{eq-H} and \eqref{scale-H}, $D^2u(rp)=H(p)+4\delta J\log r$
for $p\in\Sph^3$. Let $\Pi$ be the orthogonal projection of $\Sym(4)$
onto $J^\perp$, i.e., $\Pi M=M-\frac14\langle M,J\rangle J$.
By $z^T(\Pi M)z=z^TMz$ for $z\in\cT$ and Proposition~\ref{prop-main},
$$
 \lambda_1\big(\Pi H(p)-\Pi H(q)\big)\ge c_\delta d(p,q)
 \ge c\norm{\Pi H(p)-\Pi H(q)}.
$$
Here we used the smoothness and evenness of $H$. The local maps in
Lemma~\ref{lem-smooth} are obtained as in the proof of Theorem~\ref{main-thm}.

We apply the proof of Lemma~\ref{lem-smooth} in $J^\perp$ to the set
$\{\Pi H(p)\mid p\in\Sph^3\}$, restricting $A$ in both maxima to
$J^\perp$. In fact, $I,zz^T\in J^\perp$ for $z\in\cT$, so
\eqref{eq-strong} follows by using the vector $z$ in \eqref{eq-main}.
Composing the resulting function with $\Pi$ gives the desired $F$.
The ellipticity estimates in Steps 2 and 3 hold since
$\langle A,\Pi N\rangle=\langle A,N\rangle$ for $A\in J^\perp$,
and $\norm{\Pi N}\le\norm N$.

\smallskip
\noindent\emph{Theorem~\ref{thm-power}.}
For $0<\eps<1$ sufficiently small, let
\[
 u(x):=|x|^{-\eps}\left(G(x)-\frac{2\delta}{\eps}Q(x)\right),
 \qquad x\ne0 .
\]
By homogeneity, $|Du(x)|+r\norm{D^2u(x)}\le C_\eps r^{1-\eps}$,
where $r=|x|>0$. The preceding argument gives
$u\in C^{1,1-\eps}(B_1)$. The exponent is optimal since
$Du(rp)=r^{1-\eps}Du(p)$ and $\partial_{\eta_1}u(e_1,0)=2$.

Expanding $e^{-\eps\log|x|}$ in $\eps$ on $1/2\le|x|\le2$ gives,
on $\Sph^3$,
\[
 H_\eps(p):=D^2u(p)=-\frac{4\delta}{\eps}J+H(p)+O_{C^1}(\eps).
\]
Since $D^2u(rp)=r^{-\eps}H_\eps(p)$, it suffices to compare $H_\eps(p)$
and $bH_\eps(q)$ for $0\le b\le1$. By evenness, for
$\tau=-4\delta(1-b)/\eps$ we have
$$
 H_\eps(p)-bH_\eps(q)=H(p)-H(q)+\tau J+E \quad \text{and}\quad
 \norm E\le C_\delta\eps\big(d(p,q)+|\tau|\big).
$$
Here we used $1-b=\eps|\tau|/(4\delta)$ and the $C^1$ estimate for
the error on $\Sph^3$. By \eqref{eq-all} applied in both orders,
$$
 \lambda_1\big(\pm(H_\eps(p)-bH_\eps(q))\big)
 \ge c\big(d(p,q)+|\tau|\big)\ge c'\norm{H_\eps(p)-bH_\eps(q)}
$$
for $c,c'>0$ independent of $\eps$. Thus \eqref{eq-support} holds
on the union of the rays through $H_\eps(p)$, including $0$.

Let $V_\eps(p):=H_\eps(p)/\norm{H_\eps(p)}$ and $S:=V_\eps(\Sph^3)$.
Taking $b=\norm{H_\eps(p)}/\norm{H_\eps(q)}$ when this ratio is at
most one gives $\norm{V_\eps(p)-V_\eps(q)}\ge c_{\delta,\eps}d(p,q)$.
Thus the local maps for $S$ are obtained as before.

We indicate the modifications in the proof of Lemma~\ref{lem-smooth}.
In Step 1, at $Y\in S$ we use the local map
$M\mapsto\norm M p_Y(M/\norm M)$ onto the union of rays near $Y$.
We extend $g$ from the sphere by homogeneity of degree one and set
$g(0)=0$. Its gradient on $S$ is unchanged since the derivative in
the radial direction is zero. In Step 2 we take
$$
 K_a:=\{0\}\cup\{rX\mid r>0,\ \norm X=1,\ \operatorname{dist}(X,S)\le a\}.
$$
By homogeneity we may assume $\max\{\norm X,\norm Y\}=1$ in the proof
of \eqref{eq-near}. The infimum defining $f$ is finite since
$g(Y)+\mathcal P(-Y)\ge0$ and $\mathcal P$ is Lipschitz.

In Step 3 we choose $\chi$ on the unit sphere as before and take
$\rho(M)=\tau\norm M(1-\chi(M/\norm M))$ for $M\ne0$, $\rho(0)=0$.
This function is Lipschitz by homogeneity and smoothness away from $0$.
Choosing $\tau$ small depending on $\eps$ makes its Lipschitz constant
at most $1/(2\sqrt n L)$. Thus \eqref{variable-smoothing} gives a
uniformly elliptic operator $\mathcal F$, homogeneous of degree one
and smooth away from $0$, with ellipticity constants independent of
$\eps$. Since $\inf_{B_1\setminus\{0\}}\norm{D^2u}>0$, we can apply
\eqref{variable-smoothing} once more with $f=\mathcal F$ and a smooth
$\rho\ge0$, positive at $0$ and supported in a small ball disjoint
from the Hessians in $B_1\setminus\{0\}$. Multiplying $\rho$ by a
small constant, we may assume
$\operatorname{Lip}(\rho)\operatorname{Lip}(\mathcal F)\le1/4$.
This gives the desired smooth $F$ with lower ellipticity constant $1/4$.

If $F(D^2u)=0$ in $\R^4$, then $F$ cannot be differentiable at $0$.
Otherwise $F(sH_\eps(p))=0$ for $s>0$ would imply
$\langle\nabla F(0),H_\eps(p)\rangle=0$ as in \cite{NY}. Since
$\nabla F(0)>0$, a linear change of variables gives a harmonic
function with a removable singularity at $0$, contradicting the
homogeneity of degree $2-\eps$ of the nonzero function $u$.

\begin{remark}
For every sufficiently small $\eps>0$, after multiplying the solutions
in Theorems~\ref{thm-log} and~\ref{thm-power} by suitable positive
constants, we can take the same smooth uniformly elliptic operator
$F$ in all three theorems.

Indeed, for $p\in\Sph^3$ there exist unit vectors $z_\pm\in\cT$ with
$\pm z_\pm^TD^2G_0(p)z_\pm\ge c>0$, where $c$ is independent of $p$.
By \eqref{eq-A0}, $\det A<0$ unless $\alpha=\beta=0$. In the first
case sum \eqref{eq-decompose} over $\zeta=e_1,e_2$. In the second,
$A=0$ and $B_{22}$ is nonzero and trace-free, so take $a=0$, $b=1$.
The uniform bound follows from compactness. By Lemma~\ref{lem-limit}
and the expansion of $H_\eps$, the same assertion holds for $H(p)$
and $H_\eps(p)$. In particular,
$$
 c\le\norm{\Pi H(p)}\le C \quad \text{and}\quad c\le\norm{\Pi H_\eps(p)}\le C.
$$
We may include $\R J$ in the zero sets of the operator in
Theorem~\ref{thm-log} and of $\mathcal F$ by adjoining $0$ to
$\Pi H(\Sph^3)$ and $\pm J/2$ to $S$, respectively. To compare $H_\eps(p)$ with $sJ$,
use $z_\pm$ for bounded $|4\delta/\eps+s|$ and eigenvectors of $J$
for large $|4\delta/\eps+s|$.

We pass from $F_0$ to $F_1$ by taking
$(1-\chi(D))F_0+\chi(D)F_1$, where $\chi$ increases smoothly from
$0$ to $1$ on $[R,RT]$ and $|\chi'(s)|\le C/(s\log T)$ for $s>0$.
Such a function is obtained by applying a fixed smooth cutoff to
$\log(s/R)/\log T$.

First take $D=\norm M$ and $R>\max_{A\in\cH}\norm A$ to pass from
the first operator to the second. Next take $D=\norm{\Pi M}$ and
$R$ larger than the preceding $RT$ and the projected Hessian norms
of the first two solutions to pass to $\mathcal F$. At each step
we replace the new solution and its operator by $au$ and $aF_1(M/a)$,
with $a$ so large that $D(aD^2u)>RT$ on the punctured domain in question.

In the first step both operators vanish at $0$. In the second step,
when $R<D<RT$, the two operators being compared are the rescaled
second operator and $\mathcal F$, both vanishing at $M-\Pi M$.
Thus $|F_1(M)-F_0(M)|\le CD$ in either case. Since
$\norm{\nabla D}\le1$ where $D>0$, the extra term in the gradient
is bounded by $C/\log T$. Taking $T$ large gives uniform ellipticity.
\end{remark}


\begin{thebibliography}{99}

\bibitem{CC-jmpa}
X. Cabr\'e and L. A. Caffarelli,
\emph{Interior $C^{2,\alpha}$ regularity theory for a class of
nonconvex fully nonlinear elliptic equations},
J. Math. Pures Appl. \textbf{82} (2003), 573--612.

\bibitem{Caffarelli1995FullyNE}
L. A. Caffarelli and X. Cabr\'e,
\emph{Fully Nonlinear Elliptic Equations},
Amer. Math. Soc. Colloq. Publ., vol.~43,
American Mathematical Society, Providence, RI, 1995.

\bibitem{CY}
L. A. Caffarelli and Y. Yuan,
\emph{A priori estimates for solutions of fully nonlinear equations
with convex level set},
Indiana Univ. Math. J. \textbf{49} (2000), 681--695.

\bibitem{Chu-1}
B.Z. Chu,
\emph{On singular sets of fully nonlinear uniformly elliptic equations},
\newblock \href{https://arxiv.org/abs/2608.18217v2}{arXiv:2608.18217v2} [math.AP].

\bibitem{Chu}
{\sc ---}
\emph{Nirenberg's theorem and singular solutions from traceless
symmetric matrices},
\newblock \href{https://arxiv.org/abs/2609.25416}{arXiv:2609.25416} [math.AP].

\bibitem{Evans-82}
L. C. Evans,
\emph{Classical solutions of fully nonlinear, convex, second-order
elliptic equations},
Comm. Pure Appl. Math. \textbf{35} (1982), 333--363.


\bibitem{XX-book}
X. Fern\'andez-Real and X. Ros-Oton,
\emph{Regularity theory for elliptic {PDE}},
Zur. Lect. Adv. Math. 28, EMS Press, Berlin, 2022.





\bibitem{Krylov-82}
N. V. Krylov,
\emph{Boundedly nonhomogeneous elliptic and parabolic equations},
Izv. Akad. Nauk SSSR Ser. Mat. \textbf{46} (1982), 487--523;
English transl. in Math. USSR Izv. \textbf{20} (1983), 459--492.


\bibitem{Mooney-review}
C. Mooney,
Book review for
\emph{{R}egularity theory for elliptic {PDE}},
by X. Fern\'andez-Real and X. Ros-Oton.
Bull. Amer. Math. Soc. \textbf{61} (2024), 515--524.

\bibitem{NTV}
N. Nadirashvili, V. Tkachev, and S. Vl\u{a}du\c{t},
\emph{A non-classical solution to a Hessian equation from Cartan
isoparametric cubic},
Adv. Math. \textbf{231} (2012), 1589--1597.

\bibitem{NTVBook}
{\sc ---}
\emph{Nonlinear elliptic equations and nonassociative algebras},
Math. Surveys Monogr. 200,
American Mathematical Society, Providence, RI, 2014.


\bibitem{NV4}
N. Nadirashvili and S. Vl\u{a}du\c{t},
\emph{Homogeneous solutions of fully nonlinear elliptic equations in four dimensions},
Comm. Pure Appl. Math. \textbf{66} (2013), 1653--1662.

\bibitem{NV5}
{\sc ---}
\emph{Singular solutions of Hessian elliptic equations in five dimensions},
J. Math. Pures Appl. \textbf{100} (2013), 769--784.

\bibitem{NY}
N. Nadirashvili and Y. Yuan,
\emph{Homogeneous solutions to fully nonlinear elliptic equations},
Proc. Amer. Math. Soc. \textbf{134} (2006), 1647--1649.

\bibitem{Nirenberg}
L. Nirenberg,
\emph{On nonlinear elliptic partial differential equations and
H\"older continuity},
Comm. Pure Appl. Math. \textbf{6} (1953), 103--156.

\bibitem{S}
L. Silvestre,
\emph{Singular solutions to parabolic equations in nondivergence form},
Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{23} (2022), 993--1011.

\bibitem{Teixeira-survey}
E. V. Teixeira,
\emph{Regularity theory for nonlinear diffusion processes},
Notices Amer. Math. Soc. \textbf{67} (2020), 475--483.

\end{thebibliography}
\end{document}